\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\refq}{q_{\mathrm{ref}}}
\newcommand{\cC}{c_{\mathrm C}}
\newcommand{\cQ}{c_{\mathrm Q}}
\newcommand{\paxis}{p_{\mathrm{ax},n}}
\newcommand{\Id}{\mathbb{I}}
\newcommand{\xor}{\mathbin{\oplus}}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\DeclareMathOperator{\Bin}{Bin}
\hypersetup{pdftitle={Exact classical imitation thresholds for many-query random access codes with responsive shared labels},pdfauthor={Lin Tao}}

\title{Exact classical imitation thresholds for many-query random access codes with responsive shared labels}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\\small teller.lin@outlook.com \quad ORCID: 0009-0004-1291-515X}
\date{27 December 2026. Revision 1 (disclosure update)}

\begin{document}
\maketitle

\begin{abstract}
Random access codes compare a one-bit classical carrier with a single qubit, but the usual comparison presupposes that any shared randomness is input independent. We study a one-way classical protocol in which an accessible shared label may respond to the uniformly sampled preparation string, subject to a common-reference total-variation radius $\eta$ for every input. The query is uniformly and privately sampled after the message. For every number $n$ of queried bits, the optimal mean success is exactly
$P_n(\eta)=\eta+\int_\eta^1 Q_{S_n}(u)\,du$,
where $Q_{S_n}$ is the increasing quantile of $S_n=\max(B,n-B)/n$, $B\sim\Bin(n,1/2)$.
A stochastic-order coupling proves the converse for arbitrary shared-label alphabets and stochastic devices. An explicit shell transfer attains the bound in every input--query cell simultaneously while leaving the unconditional label distribution equal to the fixed reference. Perfect success is first possible at $\eta=1-2^{1-n}$. A uniform quantile central limit theorem gives the growing-query envelope. For symmetric targets of success $1/2+c/\sqrt n$, with $1/\sqrt{2\pi}<c<\sqrt{2/(3\pi)}$, the sharp classical imitation radius is $2(c-1/\sqrt{2\pi})/\sqrt n+O(n^{-3/2})$, with an eventual exact formula on both parities. A known three-axis one-qubit construction, symmetrized by independent shared randomness, realizes these targets. Its undiluted leading imitation coefficient is $0.12343317112069585\ldots$. The result concerns the full normalized symmetric input--output table after averaging shared labels, not comparisons of label-resolved records or a general device-independent certification theorem.
\end{abstract}

\section{Introduction}

In an $n\to1$ random access code (RAC), a sender sees $n$ uniformly random bits, transmits a short carrier, and a receiver must recover a randomly requested bit. The one-bit classical and single-qubit cases with input-independent shared randomness have been studied extensively. The optimal classical majority strategy, its exact finite-$n$ success, and quantum strategies based on Bloch-vector random walks are given by Ambainis et al.~\cite{ambainis2008}. Biased RACs optimize protocols for nonuniform input distributions~\cite{alves2023}. Other work examines RAC witnesses with partially free inputs~\cite{zhou2015,zhou2016}, and measurement dependence more broadly in Bell models~\cite{hall2010}. These settings motivate a different calibration question: what if a shared label, available to both devices, can respond to the preparation string, but every conditional label law is certified close to one common reference?

A uniform marginal distribution for the label alone is insufficient to certify input independence. Moreover, a row-wise total-variation (TV) constraint does not force every conditional law to contain the same input-independent component of a specified weight. It permits transferring mass between reference atoms, in particular taking mass from unfavorable labels and placing it on favorable ones. The magnitude and geometry of that transfer determine the classical imitation threshold.

The main question addressed here is the exact classical calibration boundary for symmetric normalized many-query RAC tables, with all input--query cells retained. There are three contributions. First, we establish the classical envelope for all $n$ and all radii: among two-word codebooks, the antipodal one maximizes the \emph{entire score distribution in stochastic order}, not only its mean. This enables an exact trimmed-TV converse. Second, we give an attaining protocol which has one unchanged reference, a single counted responsive shared label, and an identical success probability in each cell. Third, we determine the uniform growing-$n$ limit and the sharp first-segment inverse for physically realizable qubit targets.

The quantum code used for comparison is not new. Neither the classical majority baseline nor the independent-shared-randomness three-axis scheme is claimed as a contribution. Our result identifies its precise vulnerability to the stipulated calibrated preparation-dependent label. Although the score bound holds for any normalized table, the exact converse-to-attainment statement is for symmetric tables. The result does not classify arbitrary asymmetric one-qubit behaviors.

\section{Operational model and target record}\label{sec:contract}

Fix $n\ge1$. The input $X$ is uniform on $\{0,1\}^n$. Before transmission a shared label $\tau$ is drawn with conditional probability law $q_x$ on a common measurable space $\mathcal T$, and is available to both devices. There is one fixed probability law $\refq$ on $\mathcal T$ such that
\begin{equation}
 \max_{x\in\{0,1\}^n}\TV(q_x,\refq)\le\eta,\qquad
 0\le\eta\le 1,\qquad
 \TV(P,Q)=\sup_A|P(A)-Q(A)|.
 \label{eq:tv}
\end{equation}
Thus TV is half the variation norm, or half the $\ell^1$ distance for discrete laws. The reference is fixed across inputs in a realization, not chosen separately for each $x$.

The sender transmits exactly one classical bit $M$, with stochastic encoding kernel $E(m|x,\tau)$. Only after that transmission the receiver is given $Y$ uniform on $[n]=\{1,\ldots,n\}$ and independent of all earlier variables, including $X,\tau,M$. It produces $b\in\{0,1\}$ by a kernel $D(b|m,y,\tau)$. Private local randomness is allowed, but any shared randomness used by the devices must be part of the counted label. There is no additional carrier or postselection. The physical probability law factors as
\begin{equation}
 P(b|x,y)=\int_{\mathcal T}q_x(d\tau)
 \sum_{m=0}^1 E(m|x,\tau)D(b|m,y,\tau).
 \label{eq:factor}
\end{equation}
In particular the encoder has no information about the actual query, and after conditioning on $M,\tau,Y$ the receiver has no further access to $X$.

The observed record here is $P(b|x,y)$, or equivalently
$P(x,y,b)=2^{-n}n^{-1}P(b|x,y)$, with both outcomes in every $2^n n$ cells. The uniform score is
\begin{equation}
 p=\frac{1}{n2^n}\sum_{x,y}P(b=x_y|x,y).
 \label{eq:score}
\end{equation}
A symmetric target of success $p_\star$ has in each cell
\begin{equation}
 P_\star(b|x,y)=
 \begin{cases}p_\star,&b=x_y,\\1-p_\star,&b\ne x_y.\end{cases}
 \label{eq:target}
\end{equation}
This specifies a full normalized table, not only a score. The label is accessible to both devices but is averaged over in this target; equality of $P(\tau,b|x,y)$ or of seed-conditioned records is not part of the imitation requirement.

The optimization below allows every legal label space, common reference, and pair of kernels. The upper bound applies even for an externally prescribed reference. Sharpness is existential over the permissible references and alphabets: the theorem does not assert attainability for each fixed reference. In particular no alphabet-size or entropy bound is imposed. The reference may depend on $n$.

\section{The finite-query envelope}\label{sec:finite}

Let $B_n\sim\Bin(n,1/2)$, and let
\begin{equation}
 S_n=\frac{\max(B_n,n-B_n)}{n},\qquad Q_n(u)=Q_{S_n}(u)
 \label{eq:S}
\end{equation}
be its increasing quantile for $0<u<1$. Values at the two endpoints do not affect the integrals.

\begin{theorem}[Exact responsive-label envelope]\label{thm:main}
For the model \eqref{eq:tv}--\eqref{eq:score} the optimal uniform score is
\begin{equation}
 \boxed{P_n(\eta)=\eta+\int_\eta^1 Q_n(u)\,du
 =\E S_n+\int_0^\eta[1-Q_n(u)]\,du.}
 \label{eq:envelope}
\end{equation}
For every $n$ and $\eta$ the upper bound is attained with
$P(b=x_y|x,y)=P_n(\eta)$ for all $x,y$. The attaining model has
$2^{-n}\sum_x q_x=\refq$. Perfect score is attained if and only if
$\eta\ge 1-2^{1-n}$, including the trivial $n=1$ case. The function
$P_n$ is nondecreasing, concave, and piecewise affine.

For any symmetric record \eqref{eq:target} with
$p_\star\in[P_n(0),1]$, the minimum calibration radius for reproducing
the entire record is
\begin{equation}
 \eta_n^*(p_\star)=\min\{\eta\in[0,1]:P_n(\eta)\ge p_\star\}.
 \label{eq:inverse}
\end{equation}
\end{theorem}

The proof is constructive. We first identify the law of the score under the reference, then use TV to bound its upper-trimmed integral.

\subsection{Stochastic receiver reduction}

For fixed label $\tau$, a deterministic receiver is specified by two binary words $w_0,w_1\in\{0,1\}^n$, where $w_m[y]$ is its answer for message $m$ and query $y$. The sender must choose a message before $y$ is sampled. Consequently the best average score given $x$ is
\begin{equation}
 s(x;w_0,w_1)=1-\frac{\min\{\dist(x,w_0),\dist(x,w_1)\}}{n},
 \label{eq:nearest}
\end{equation}
with $\dist$ the Hamming distance. Stochastic choice of message gives a convex mixture and cannot improve this maximum.

To cover a randomized receiver, attach to $\tau$ two random words sampled by a finite kernel $K(dw_0,dw_1|\tau)$: the product of the $2n$ Bernoulli distributions $D(\cdot|m,y,\tau)$. The joint draw reproduces each individual output marginal; it is a coupling of potential classical outputs, not a simultaneous measurement assumption. Applying $K$ to every $q_x$ and to $\refq$ gives enlarged laws with one common reference. For any event in the enlarged space, its conditional indicator expectation under $K$ is in $[0,1]$, so TV contracts; projecting back onto $\tau$ proves equality:
\begin{equation}
 \TV(q_xK,\refq K)=\TV(q_x,\refq)\le\eta.
 \label{eq:kernel}
\end{equation}
The kernel is finite-valued and requires only measurability of the given probabilities. The enlarged label can be sampled before the fresh query. With the old encoder ignoring the added words the old record is unchanged; allowing it to know these words and optimize its bit is a relaxation for the converse only. No additional uncounted coin is granted in the attaining model.

We may therefore use \eqref{eq:nearest} as an upper bound on the conditional score at an enlarged reference label. For deterministic models the same formula holds directly.

\subsection{Stochastic-order coupling}

For any word pair at distance $d$, $0\le d\le n$, the law of the optimized score under uniform $x$ is
\begin{equation}
 S_d^{(n)}\overset{\mathrm{law}}=
 \frac{U+\max(V,d-V)}{n},
 \quad U\sim\Bin(n-d,1/2),\quad V\sim\Bin(d,1/2),
 \label{eq:scorelaw}
\end{equation}
where $U,V$ are independent. Indeed, agreement coordinates contribute common matches, whereas disagreement coordinates contribute either $V$ or $d-V$. Let $R_j$ denote a sum of $j$ independent fair signs ($R_0=0$). Equivalently,
$2n(S_d^{(n)}-1/2)$ has the law of $R_{n-d}+|R_d|$ with independent walks.

\begin{lemma}[All-cutoff optimality]\label{lem:dominance}
For first-order stochastic dominance,
\[
 S_0^{(n)}\preceq_{\mathrm{st}} S_1^{(n)}
 \preceq_{\mathrm{st}}\cdots\preceq_{\mathrm{st}}
 S_n^{(n)}=S_n\quad\text{in law}.
\]
Adjacent distributions are equal exactly when the smaller distance $d$ is odd. Thus for even $n$ the maximal score law also occurs at $d=n-1$, and for odd $n$ only at $d=n$.
\end{lemma}

\begin{proof}
Fix $d<n$. Take independent $A=R_d$, $B=R_{n-d-1}$ and a fair sign $\epsilon$. Set $\sigma(A)=\operatorname{sign}(A)$ if $A\ne0$ and $\sigma(0)=1$. Define
\begin{align*}
 W&=B+\epsilon+|A|,\\
 W'&=B+|A+\sigma(A)\epsilon|.
\end{align*}
Since $\sigma(A)\epsilon$ is fair conditional on $(A,B)$, both variables have the required walk marginals. For $A\ne0$, integrality implies $|A|\ge1$ and $|A+\sigma(A)\epsilon|=|A|+\epsilon$. For $A=0$ the former quantity is $1\ge\epsilon$. Hence $W'\ge W$ pathwise. If $d$ is odd, $A$ cannot be zero and equality holds identically. If $d$ is even, $\Prob(A=0)>0$ and $W'-W=2$ on the event $A=0,\epsilon=-1$ of positive probability; all other differences vanish. The distributions then have strictly different means as well. Iterating the couplings proves the claim, including the last possible top tie.
\end{proof}
The lemma controls every increasing test of the score, not just its mean. This is what is needed in the following TV step. It is not a uniqueness claim for optimal protocols after trimming or saturation.

\subsection{Upper trimming under a common row-wise radius}

Write $s=s(x;w_0,w_1)$ on the enlarged space, omitting the kernel notation. For any $t\in[0,1]$ the hinge $(s-t)_+$ is in $[0,1-t]$ and $s\le t+(s-t)_+$. The TV inequality for functions in this interval gives, row by row,
\begin{align}
 \int s\,dq_x
 &\le t+\int(s-t)_+\,dq_x\notag\\
 &\le \eta+(1-\eta)t+\int(s-t)_+\,d\refq.
 \label{eq:hinge}
\end{align}
Average over the uniform preparation string. The single common reference is independent of $x$ in the last term of \eqref{eq:hinge}. At each reference label the uniform $x$ law is \eqref{eq:scorelaw}, and Lemma~\ref{lem:dominance} bounds its hinge by $\E(S_n-t)_+$. Thus for every $t$,
\begin{equation}
 p\le \eta+(1-\eta)t+\E(S_n-t)_+.
 \label{eq:dual}
\end{equation}

For any $t\in[0,1]$,
\[
 \int_\eta^1 Q_n(u)\,du\le (1-\eta)t+
 \int_0^1(Q_n(u)-t)_+\,du.
\]
Take $t$ a quantile at $\eta$ to obtain equality, because the part of the quantile above $\eta$ lies at or above $t$ and the part below lies at or below it. If the cut passes through an atom, precisely the necessary fraction of that atom is retained. At $\eta=0,1$ the choices $t=0,1$ work. Since the last integral equals $\E(S_n-t)_+$, minimizing the bound \eqref{eq:dual} proves the converse in \eqref{eq:envelope}. There is no interchange of an optimization over codebooks with an infimum over $t$: the bound holds first for every codebook and all $t$. No common-contamination assumption was used.

\subsection{Attainment: shell transfer with fixed reference}\label{sec:attain}

For a concrete legal protocol let $\tau=(a,j)$, with $a\in\{0,1\}^n$ and $j\in\{0,1\}$. The one reference $\refq$ is uniform on these $2^{n+1}$ labels. The receiver outputs $b=a_y\xor M$. Thus its two words are $a$ and its complement. The sender chooses the nearer of them for $x$, setting $M=j$ if the distances tie. The tie bit is explicitly part of the calibrated label.

The reference score at $a$ in the row $x$ is
$s_x(a)=\max(\dist(x,a),n-\dist(x,a))/n$.
For each row its distribution is $S_n$. Denote the shell probabilities by
\begin{equation}
 h_k=\Prob(S_n=k/n)=
 \begin{cases}
 2^{-n}\binom nk,& k=n/2\ \text{(even $n$)},\\
 2^{1-n}\binom nk,& n/2<k\le n,
 \end{cases}
 \label{eq:shell}
\end{equation}
with $\ceil{n/2}\le k\le n$. The perfect shell consists of the four labels with $a=x$ or $a=\overline x$ and either tie bit. Its mass is $h_n=2^{1-n}$. Set
\begin{equation}
 \delta=\min(\eta,1-h_n).
 \label{eq:delta}
\end{equation}
Construct $q_x$ by withdrawing $\delta$ of reference mass from the nonperfect shells in increasing order of score, uniformly within each shell (including both $j$ values), with a fractional last shell if necessary. Deposit the withdrawn mass uniformly on the four perfect labels. The available nonperfect mass is exactly $1-h_n$, so the construction always succeeds. No negative weights occur. The law is normalized on the same label space, and its TV from the unchanged reference is exactly $\delta$ since the additions and subtractions have disjoint supports.

This is a stochastic label-generation rule permitted by the model: one may sample a reference label and then replace it, privately with the indicated fractional withdrawal probability, by a uniformly sampled perfect label for $x$. The original draw and the replacement coins are not delivered as additional resources. The sender and receiver see only the resulting label; the query still arrives independently after transmission.

The attained score in each row is
\[
 \E S_n+\delta-\int_0^\delta Q_n(u)\,du.
\]
If $\delta<\eta$, the remainder of that integral extends only over the perfect shell and its contribution cancels the increase in $\eta$. Hence the score equals \eqref{eq:envelope} for every radius.

To see equality at the level of the normalized record, let $u=a\xor x$, with weight $|u|$. Its distribution under $q_x$ is independent of $x$ and invariant under coordinate permutations. Conditional on $u$, $j$ remains fair. The rule for the message is $M=0$ for $|u|<n/2$, $M=1$ for $|u|>n/2$, and $M=j$ for $|u|=n/2$. Success is precisely $u_y=M$. Thus every pair $(x,y)$ has the same probability of success, necessarily $P_n(\eta)$. The failure probability is its complement, with neither outcome discarded.

Finally, $q_x(a,j)=r(a\xor x,j)$ for a fixed probability law $r$ on masks and tie bits. Because the tie bit is fair,
\begin{equation}
 2^{-n}\sum_x q_x(a,j)=2^{-n}\sum_u r(u,j)=2^{-n-1}.
 \label{eq:marginal}
\end{equation}
The unconditional label distribution is exactly $\refq$. It is nevertheless generally correlated with the preparation; marginal equality must not be mistaken for input independence.

For $\eta<1-h_n$, the deficit
$1-P_n(\eta)=\int_\eta^1[1-Q_n(u)]\,du$ is strictly positive. At and above that radius it is zero and the explicit protocol attains unity. The case $n=1$ has only the perfect shell and needs no transfer. This proves the sharp saturation statement.

\subsection{Finite inverse and small-query checks}

Index the distinct shell scores increasingly as $s_i$ with masses $h_i$ (in this paragraph $i$ labels the ordered shells), and put $H_i=\sum_{j\le i}h_j$, $H_0=0$. For $H_{i-1}\le\eta\le H_i$,
\begin{equation}
 P_n(\eta)=P_n(0)+\sum_{j<i}h_j(1-s_j)
  +(\eta-H_{i-1})(1-s_i).
 \label{eq:piece}
\end{equation}
The slopes $1-s_i$ decrease to zero, proving the stated concavity and piecewise affinity. For $P_n(0)<p_\star<1$, find the first $i$ for which $p_\star-P_n(0)\le\sum_{j\le i}h_j(1-s_j)$; then
\begin{equation}
 \eta_n^*(p_\star)=H_{i-1}+
 \frac{p_\star-P_n(0)-\sum_{j<i}h_j(1-s_j)}{1-s_i}.
 \label{eq:exact-inv}
\end{equation}
At $p_\star=P_n(0)$ it is zero; at $p_\star=1$ it is $1-h_n$. The converse applies to any table of that score, while the attaining symmetric protocol supplies every cell at the first crossing. This proves \eqref{eq:inverse} and completes Theorem~\ref{thm:main}. Symmetric targets with $1/2\le p_\star\le P_n(0)$ can also be obtained at radius zero by input-independent output randomization.

For two bits the score shells $1/2,1$ have mass $1/2$ each, so $P_2(\eta)=\min(1,3/4+\eta/2)$. The ideal $2\to1$ qubit success $(1+1/\sqrt2)/2$ is reproduced exactly at $\eta=(\sqrt2-1)/2$ or greater. At $n=3$ the shells $2/3,1$ have masses $3/4,1/4$, giving $P_3(\eta)=\min(1,3/4+\eta/3)$. At $n=4$ the masses are $3/8,1/2,1/8$ at $1/2,3/4,1$; the slopes are $1/2,1/4,0$. In particular the general law is not a single unsaturated line.

\section{Growing number of queries}\label{sec:asymptotics}

\subsection{Uniform Gaussian quantile law}

Let $L_n=\sum_{i=1}^n \epsilon_i$ for independent fair signs. Then
$S_n=1/2+|L_n|/(2n)$ in law. Write $\phi,\Phi$ for the standard normal density and distribution function.

\begin{theorem}[Uniform limit]\label{thm:clt}
As $n\to\infty$, uniformly for $0\le\eta\le1$,
\begin{equation}
 P_n(\eta)=\frac{1+\eta}{2}
 +\frac{\phi\!\left(\Phi^{-1}((1+\eta)/2)\right)}{\sqrt n}
 +o(n^{-1/2}),
 \label{eq:clt}
\end{equation}
where $\phi(+\infty)=0$. In particular if $\sqrt n\,\eta_n\to a\ge0$ finite, then
\[
 \sqrt n\,[P_n(\eta_n)-1/2]\longrightarrow
 \cC+a/2,\qquad \cC=1/\sqrt{2\pi}.
\]
\end{theorem}

\begin{proof}
The variables $V_n=|L_n|/\sqrt n$ converge in distribution to $|Z|$ for standard normal $Z$. Since $\E V_n^2=1$, their first moments are uniformly integrable. Quantiles of $V_n$ converge almost everywhere on $(0,1)$ to those of $|Z|$, by continuity and strict increase of the half-normal distribution on its positive support. On the common uniform-quantile probability space, the second moments give uniform integrability and thus convergence in $L^1$. Consequently
\[
 \sup_{\eta\in[0,1]}\left|
 \int_\eta^1[Q_{V_n}(u)-Q_{|Z|}(u)]\,du\right|
 \le \int_0^1|Q_{V_n}-Q_{|Z|}|\,du\longrightarrow0.
\]
The half-normal quantile is $\Phi^{-1}((1+u)/2)$; a change of variables gives
$\int_\eta^1 Q_{|Z|}(u)\,du=2\phi(\Phi^{-1}((1+\eta)/2))$.
Substituting $Q_n=1/2+Q_{V_n}/(2\sqrt n)$ into \eqref{eq:envelope} yields \eqref{eq:clt}, uniformly including the saturated region. The scaled-radius claim follows by continuity at $\eta=0$.
\end{proof}

\subsection{Exact zero-radius baseline and first segment}

The known classical baseline~\cite{ambainis2008} is recovered from \eqref{eq:envelope}:
\begin{equation}
 P_n(0)=\frac12+\frac{\E|L_n|}{2n}
 =\frac12+2^{-n}\binom{n-1}{\floor{(n-1)/2}}.
 \label{eq:baseline}
\end{equation}
To verify the finite identity, sum positive signed-walk values using
$(n-2k)\binom nk=n[\binom{n-1}k-\binom{n-1}{k-1}]$ for $k<n/2$, and double by symmetry. For $n=2m$ or $2m+1$, the excess above $1/2$ equals $\tfrac12 4^{-m}\binom{2m}m$. Stirling expansion gives, in terms of $n$,
\begin{equation}
 P_n(0)-\frac12=\frac{\cC}{\sqrt n}
 \begin{cases}
 1-\dfrac1{4n}+O(n^{-2}),& n\ \mathrm{even},\\[2pt]
 1+\dfrac1{4n}+O(n^{-2}),& n\ \mathrm{odd}.
 \end{cases}
 \label{eq:parity}
\end{equation}
The sign change is relevant to the inverse at subleading order.

Set $s_{\min}=\ceil{n/2}/n$ and $h_{\min}=\Prob(S_n=s_{\min})$. For even $n$, $h_{\min}=2^{-n}\binom n{n/2}$; for odd $n$ it is $2^{1-n}\binom n{(n-1)/2}$. By the same Stirling approximation,
\begin{equation}
 \sqrt n\,h_{\min}(1-s_{\min})\longrightarrow
 \begin{cases}\cC,& n\ \mathrm{even},\\2\cC,& n\ \mathrm{odd}.
 \end{cases}
 \label{eq:capacity}
\end{equation}
This quantity is the excess score available on the first linear segment, scaled by $\sqrt n$.

\begin{corollary}[Sharp fixed-coefficient threshold]\label{cor:inverse}
Let $\cQ=\sqrt{2/(3\pi)}$ and fix $\cC<c<\cQ$. For the symmetric target $p_n=1/2+c/\sqrt n$ and all sufficiently large $n$,
\begin{equation}
 \eta_n^*(p_n)=
 \frac{1/2+c/\sqrt n-P_n(0)}{1-\ceil{n/2}/n}
 =\frac{2(c-\cC)}{\sqrt n}+O(n^{-3/2}).
 \label{eq:sharp}
\end{equation}
The exact first equality holds eventually on both parities.
\end{corollary}

\begin{proof}
The numerator is positive eventually by \eqref{eq:parity}. Its scaled limit is $c-\cC<\cQ-\cC<\cC$, strictly below either capacity in \eqref{eq:capacity}. Thus the first segment attains the target eventually, with the displayed exact inverse. The denominator is $1/2$ for even $n$, $(1-1/n)/2$ for odd $n$. Expanding with \eqref{eq:parity} proves the claimed error. More explicitly the coefficient of $n^{-3/2}$ is $\cC/2$ for even $n$ and $2(c-\cC)-\cC/2$ for odd $n$, with remaining $O(n^{-5/2})$ for fixed $c$.
\end{proof}
For calibration radii $a/\sqrt n$ with fixed $a<2(c-\cC)$, classical imitation is excluded eventually; for $a>2(c-\cC)$ it is possible eventually. At leading equality one must use the finite inverse rather than assert strictness from the leading term.

\section{A physical symmetric single-qubit benchmark}\label{sec:qubit}

We now verify physical realizability of the targets in Corollary~\ref{cor:inverse}. The underlying axis code is the known balanced-coordinate measurement construction of Ambainis et al.~\cite[Sec.~3.8.2, Eq.~(85)]{ambainis2008}. The following calculation fixes the exact state and measurement law, its symmetrization and the relevant asymptotic constant.

Partition $[n]$ into three sets $I_j$ of sizes $n_j$ differing by at most one. Let
\[
 T_j(z)=\sum_{i\in I_j}(-1)^{z_i},\qquad
 T(z)=(T_1(z),T_2(z),T_3(z)).
\]
For preparation string $z$, send the qubit state
\begin{equation}
 \rho_z=\tfrac12(\Id+r_z\cdot\boldsymbol\sigma),
 \qquad
 r_z=
 \begin{cases}T(z)/\|T(z)\|,&T(z)\ne0,\\0,&T(z)=0,\end{cases}
 \label{eq:state}
\end{equation}
with the three Pauli matrices $\boldsymbol\sigma$. Nonnegative eigenvalues and unit trace follow from $\|r_z\|\le1$. For $i\in I_j$, query $i$ is measured with the normalized projective POVM
$M_{b|i}=(\Id+(-1)^b\sigma_j)/2$. Cell success is $[1+(-1)^{z_i}r_{z,j}]/2$. Averaging over the fresh uniform query gives $1/2+\|T(z)\|/(2n)$. Under uniform $z$ the average score is
\begin{equation}
 \paxis=\frac12+\frac1{2n}\E\sqrt{T_1^2+T_2^2+T_3^2},
 \label{eq:axis}
\end{equation}
where the $T_j$ are independent symmetric walks of $n_j$ steps. For completeness the expectation is exactly the finite sum
\[
 2^{-n}\sum_{k_1=0}^{n_1}\sum_{k_2=0}^{n_2}\sum_{k_3=0}^{n_3}
 \prod_{j=1}^3\binom{n_j}{k_j}
 \sqrt{\sum_{j=1}^3(n_j-2k_j)^2}.
\]
This is the axis-walk expression in the earlier literature.

As $n\to\infty$, independent CLTs give $T/\sqrt n\Rightarrow N(0,I_3/3)$, and the exact second moment $\E\|T/\sqrt n\|^2=1$ implies convergence of the norm expectation. A standard three-dimensional normal has radial mean $2\sqrt{2/\pi}$, by integration of its radial density $\sqrt{2/\pi}\,r^2e^{-r^2/2}$ for $r\ge0$. Hence
\begin{equation}
 \paxis=\frac12+\frac{\cQ}{\sqrt n}+o(n^{-1/2}),
 \qquad \cQ=\sqrt{\frac2{3\pi}}=\frac{2}{\sqrt3}\cC>\cC.
 \label{eq:cq}
\end{equation}
This coefficient also occurs for the random-measurement construction of Ref.~\cite[Sec.~3.8.1, Eq.~(84)]{ambainis2008}. We need no claim that the balanced-axis family is optimal among all single-qubit RACs.

\subsection{Symmetrization of the full normalized table}

The raw code \eqref{eq:state}--\eqref{eq:axis} need not have a constant success probability at each cell. Before the inputs are sampled, let the two quantum devices share a uniform bit mask $a\in\{0,1\}^n$ and a uniform permutation $\pi$ of $[n]$, independent of each other and of $X,Y$. The sender forms $z_{\pi(i)}=x_i\xor a_i$, prepares $\rho_z$ and transmits only this qubit. On receiving the actual private query $y$, the receiver measures $\pi(y)$ and XORs the observed outcome with $a_y$.

For each fixed $x,y$ and each permutation, $z$ is uniform by the mask. Furthermore $\pi(y)$ is uniform independently of $z$. Therefore the probability of success after averaging the seed is exactly $\paxis$ in \emph{every} cell, including the correct normalization of both outcomes. This uses independent shared randomness, not a second quantum carrier; there are only three physical measurement directions although the number of query labels grows.

For fixed $\cC<c<\cQ$, eventually
$v_n=(c/\sqrt n)/(\paxis-1/2)\in(0,1)$. The mixed preparation
$v_n\rho_z+(1-v_n)\Id/2$ reduces every symmetrized bias by the factor $v_n$. It produces exactly the symmetric target $1/2+c/\sqrt n$ of Corollary~\ref{cor:inverse}. No postselection or information about the future query is used.

\begin{corollary}[Undiluted benchmark]
The undiluted symmetrized axis table has eventual exact imitation radius
\[
 \eta_{\mathrm{ax},n}^*=
 \frac{\paxis-P_n(0)}{1-\ceil{n/2}/n}.
\]
In particular
\begin{equation}
 \eta_{\mathrm{ax},n}^*=
 \frac{2(\cQ-\cC)+o(1)}{\sqrt n}
 =\frac{0.12343317112069585\ldots+o(1)}{\sqrt n}.
 \label{eq:axthreshold}
\end{equation}
\end{corollary}
\begin{proof}
By \eqref{eq:cq} the scaled excess tends to $\cQ-\cC$, strictly between zero and the first-segment capacities on either parity. The same exact inversion as in Corollary~\ref{cor:inverse} applies. Only the $o(n^{-1/2})$ error for the undiluted threshold follows from the CLT here; the stronger fixed-$c$ remainder in \eqref{eq:sharp} is not asserted for this undiluted family.
\end{proof}

\section{Relation to prior work and limitations}\label{sec:discussion}

The zero-radius part is the ordinary shared-randomness-assisted classical RAC, whose majority baseline and finite formula are established in Ref.~\cite[Sec.~2.3, Theorem~2 and Eqs.~(24)--(30)]{ambainis2008}. That work optimizes the expectation and describes the independent-seed conversion to worst-case success. The present problem requires instead stochastic domination at every score cutoff, because taking the optimal mean does not determine a trimmed distribution. Our all-cutoff coupling and legal shell transfer give the nonlinear radius envelope, its parity ties and its saturation.

A conditional preparation distribution given a label can be described as a biased RAC in the sense of Ref.~\cite{alves2023}. But optimizing fixed biased input weights does not impose the across-row constraint \eqref{eq:tv}: the preparation and query here have their prescribed uniform independent observed law, while dependence occurs in the direction from preparation to accessible label. Related partially free source models~\cite{zhou2015,zhou2016} constrain conditional source biases with other independence premises. They are not the same as a preparation-only forward TV radius. Measurement dependence in Bell models~\cite{hall2010,hall2011} similarly concerns relaxing independence but does not have this one-way-carrier protocol and common-reference contract. The pairwise TV diameter is at most $2\eta$ by the triangle inequality, which does not identify the two constraints. Ordinary dimension bounds with input-independent shared resources (e.g.~\cite{devicente2019}) cannot be applied to a responsive label without accounting for its information. This comparison does not constitute an exhaustive priority search.

Several boundaries qualify the result.

\paragraph{Fixed reference versus an adjustable per-input reference.}
The same reference is used for every input, and the converse holds for any such reference. Exact attainment is over the full contract, not for each externally specified reference. For example a singleton alphabet cannot carry any input-dependent information; it also cannot supply independent shared randomization. The finite construction uses an alphabet growing with $n$, as allowed. The theorem does not address a fixed entropy or cardinality resource.

\paragraph{TV versus contamination.}
The stronger assertion $q_x=(1-\eta)\refq+\eta r_x$ for probability laws $r_x$ would constrain the amount of common mass left on each atom. It would imply the linear upper bound $(1-\eta)P_n(0)+\eta$ rather than the TV-trimmed optimum. Such an assumption is not equivalent to \eqref{eq:tv}. In particular the two-bit TV curve is $\min(1,3/4+\eta/2)$, not $3/4+\eta/4$.

\paragraph{A score witness versus a full table.}
The score bound is universal, but the attainable symmetric table is special. The theorem gives an if-and-only-if radius for the normalized symmetric records in the stated success range. It does not classify every asymmetric behavior with the same score, nor find an optimal qubit code. Thus the sharp imitation coefficient is for the particular family of qubit tables considered, not an all-code optimal threshold.

\paragraph{Seed or label averaging.}
The independent quantum seed is a legitimate shared classical resource of the benchmark and the entire $P(b|x,y)$ is averaged over it. The comparator uses its own calibrated responsive label; it does not have to match the quantum seed as a joint observed variable. If $P(\tau,b|x,y)$ is additionally recorded and required to agree with a genuinely input-independent label, the present construction does not establish imitation. Its unchanged unconditional marginal \eqref{eq:marginal} is not independence. There is no claim of a seed-free symmetric single-qubit realization for arbitrary $n$.

\paragraph{Operational interpretation.}
The modeled responsive variable is a shared classical label, not a demonstrated mechanical clock implementation. The input-to-label dependence and fresh-query premise are externally calibrated assumptions, not certified here. No claim is made about randomness expansion, finite-sample inference, signaling constraints beyond the specified causal order, or loophole-free device independence.

\section{Conclusion}

For a one-bit classical message assisted by a preparation-responsive shared label of common-reference TV radius $\eta$, the stochastic order of two-word scores yields an exact finite-$n$ envelope with a physical all-cell realization. The optimum is obtained by moving mass from the least successful Hamming shells to the perfect shell, rather than assuming a surviving common contamination component. The sharp critical radius for the specified symmetric, independently symmetrized one-qubit records is of order $n^{-1/2}$; the fixed-coefficient result includes a parity-controlled exact inverse and the first nontrivial remainder. The analysis quantifies a precise calibration vulnerability of these records and separates it from claims concerning stronger joint records or other shared-resource constraints.

\section*{Reproducibility}

The companion source archive contains two standard-library Python diagnostics. The first enumerates finite distance histograms and rational-budget cell laws; the independent second uses signed-walk integer multiplicities and explicitly checks the normalized joint tie-label construction, TV and the unconditional reference marginal. These finite tests supplement, rather than replace, the analytic proofs. The code requires no external data. The archive README documents commands, outputs and provenance hashes.

\section*{AI disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\small
\bibliographystyle{unsrt}
\bibliography{references}
\end{document}